\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{pdftitle={Arithmetic weights for prime gaps on the sqrt(x) log x scale},pdfauthor={Meng Tong},pdfsubject={Number theory}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\e}{\mathrm e}
\newcommand{\FT}{\mathcal F}
\newcommand{\TT}{\mathcal T}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\repo}{https://github.com/Tom-MengTong/lean-math-papers}
\newcommand{\rev}{2b3a351b6d48d919680f0fc2f6d2edf83fdf921c}
\newcommand{\src}[2]{\href{\repo/blob/\rev/papers/prime-gaps-07998/#1.lean}{\texttt{\detokenize{#2}}}}
\newcommand{\modu}[1]{\src{PrimeGaps07998/#1}{#1}}
\newcommand{\tagref}[1]{\hyperlink{formal.#1}{\textsf{\footnotesize[Lean #1]}}}
\begin{document}
\title[Arithmetic weights for prime gaps]{Arithmetic weights for prime gaps on the $\sqrt{x}\log x$ scale}
\author{Meng Tong}
\date{}
\begin{abstract}
For consecutive primes we bound the limit superior of $(p_{n+1}-p_n)/(\sqrt{p_n}\log p_n)$
by $0.7997711387038939$. At the fixed exterior penalty $36/11$,
Blanquer Robles gives a lower bound of $1/1.20786$ for the classical
Fourier quotient. We retain this penalty and his polygonal test function.
Inserting the square of a Dirichlet polynomial into the sum over zeta
zeros introduces a separate arithmetic factor. We bound its quadratic
cost by $0.95887568$ in an iterated limit and use $0.9589$ in the final
estimate. A Lean 4 formalization proves the gap bound using formal
proofs of the Riemann hypothesis and the explicit formula.
\end{abstract}
\maketitle

\section{The bound and the method}
Write $p_0=2,p_1=3,\ldots$ for the primes in increasing order. All logarithms
are natural. All terminating decimals in inequalities denote rational numbers.

\begin{theorem}\label{thm}
We have
\[
 \limsup_{n\to\infty}\frac{p_{n+1}-p_n}{\sqrt{p_n}\log p_n}
 \le 0.7997711387038939 < 0.7998 .
\]
For every sufficiently large real $x$ the interval
$(x,x+0.7998\sqrt{x}\log x]$ contains a prime.
\end{theorem}

\subsection{The scale and the Fourier quotient}
Write $G$ for the limit superior in Theorem~\ref{thm}. We seek a bound
on every sufficiently late gap, with no explicit starting index.
Under the Riemann hypothesis (RH), Cram\'er \cite{Cramer} proved
$G<\infty$ and Dudek \cite{Dudek} obtained $G\le1$.
Carneiro, Milinovich and Soundararajan \cite[Corollary~4]{CMS}
proved $G\le 1/C^+(B)<21/25$ under RH. Here
\[
 B=\limsup_{x\to\infty}
 \frac{\pi(x+\sqrt{x})-\pi(x)}{\sqrt{x}/\log x}\le36/11 .
\]
We use the upper bound $36/11$ as the exterior penalty throughout.

For a real even test function $F$ in the class of \cite{CMS}, write
$\FT F(v)=\int_{\R} F(t)\e^{-2\pi itv}\dd t$ and $s_+=\max(s,0)$.
For $1\le A<\infty$, put
\[
 D_A(F)=F(0)-A\int_{|v|>1}(\FT F(v))_+\dd v,\qquad
 R_A(F)=\frac{\norm F_1}{D_A(F)}\quad(D_A(F)>0).
\]
The infimum of this quotient in the class of \cite{CMS} is
$1/C^+(A)$. At $A=36/11$, Chirre, Pereira J\'unior and de Laat
\cite[p.~2]{CPdL} obtained $G<0.8358$ under RH. Other conditional
bounds include $G<0.8345$ in \cite[Corollary~9]{NG},
$G\le0.834050619151$ in \cite[Theorem~1]{BR} and the reported
$G<0.833945724$ in \cite[Theorem~1]{DV}. These are asymptotic
bounds, distinct from estimates valid from a specified numerical
threshold.

\subsection{What changes in the estimate}
The useful comparison here is with the whole class of test functions.
Blanquer Robles \cite[Theorem~4]{BR} gives
\[
 0.82791 < \frac{1}{1.20786}
 \le \frac{1}{C^+(36/11)} \le 0.834050619151 .
\]
The lower bound concerns the quotient at this particular penalty.
It gives no lower bound on $G$. In particular, varying $F$ alone in
$G\le R_{36/11}(F)$ cannot give the constant in Theorem~\ref{thm}.

We change the estimate on the zeros before taking absolute values.
For the polygonal Fourier transform of \cite{BR} and its inverse
transform $F_*$, we obtain
\[
 G\le 0.9589\,R_{36/11}(F_*).
\]
The factor comes from two uses of the same Dirichlet polynomial.
The square $P(\gamma)^2$ produces products of indices. A short-interval
estimate shows that inserting it changes the sum by a negligible amount.
Taking absolute values then produces $|P(\gamma)|^2$, for which ratios
of indices that are prime powers reduce the cost. We compute this cost
in Proposition~\ref{cost}. The lower bound of \cite[Theorem~4]{BR}
serves only to compare the two estimates. Our proof of the upper bound
uses the polygon data and a separate integral certificate.

We use the ordinary Riemann hypothesis in the form proved in
\cite{OAI}. It enters when the zero heights must be real. The companion
\cite{Lean} imports that theorem and uses the explicit formula from
\cite{Zeta}. Thus Theorem~\ref{thm} has no additional hypothesis.
We give the analytic argument and the calculation of the improvement
below. For lengthy finite estimates we cite the precise results proved
in the companion and explain how they enter. The last section gives
a guide to the proofs. We obtain no effective threshold. For $x=n^2$
our interval has length $1.5996\,n\log n$, which is too long to settle
the question of primes between consecutive squares.

\section{Two arithmetic estimates}\label{weights}
Let $M$ tend to infinity through the reals. Put $L=\log M$ and fix
\[
 \beta=.999999,\qquad c=.800001,\qquad b=\beta-c,\qquad
 H=.2055,\qquad \delta=H-.2,\qquad D=M^\beta .
\]
For integers $k\ge1$ write $x_k=(\log k)/L$ and
$m_k=\mu^2(k)/(L\varphi(k))$. For a weight $f$ supported on $k\le M^H$ put
\[
 R_f(d)=\sum_k m_k f(k)\prod_{p\mid k}(1-p\one_{p\mid d}).
\]
Here and below $p$ runs over primes. Write $R[y]$ for the choice
$f(k)=\one_{x_k\le y}$ restricted to the support above, and let
\[
 f_W(k)=\one_{.2<x_k\le H}\one_{P^+(k)\le M^{.17}},
\]
where $P^+$ is the largest prime factor, with $P^+(1)=1$.

A prefix is the restriction of $R_f$ to $d\le M^t$, extended by zero.
The allowed choices are
\begin{align*}
 &R[y] &&(0\le y,\ c+y\le t\le\beta),\\
 &R[37y/36] &&(.03\le y\le .17,\ c+y\le t\le\beta),\\
 &R_{f_W} &&(t=\beta).
\end{align*}
In the second line the constraint on $t$ uses the original $y$.
Set $e(d)=\one_{d=1}$ and $C(u)=\sum_{d\le D}u_d/d$.

\begin{lemma}[Short intervals]\label{short}
Let $u$ be an allowed prefix. Let $v$ be either an allowed prefix
or the specific vector $e$, given by $e(r)=\one_{r=1}$.
Uniformly in these choices and in real endpoints
$M^2/2\le Y\le Z\le 2M^2$ with $Z-Y\le M$, we have
\begin{equation}\label{pair}
 \sum_{Y<drk\le Z}u_d v_r\Lambda(k)
   =(Z-Y)C(u)C(v)+o(M).
\end{equation}
\end{lemma}
The exact quantifiers are those of \modu{SharpError}.
The proof is \texttt{HB.shortPairs} in \modu{UnitProved}.
Section~\ref{shortproof} describes the estimates behind it. \tagref{1}
In particular the lemma makes no assertion for the pair $(e,e)$.

\paragraph{Why this does not isolate primes in a short interval.}
Write $\Psi(Y,Z)=\sum_{Y<k\le Z}\Lambda(k)$.
For $v=e$ the assertion is exactly
\[
 u_1\big(\Psi(Y,Z)-(Z-Y)\big)
 +\sum_{1<d\le D_t}u_d
 \left(\Psi(Y/d,Z/d)-\frac{Z-Y}{d}\right)=o(M),
 \qquad D_t=M^t .
\]
The second term has no separate $o(M)$ bound here. Indeed, for
$j\in(Y,Z]$ the coefficient after expanding $u$ is
\[
 \sum_{d\mid j}u_d\Lambda(j/d)
 =\sum_{\substack{q\mid j\\q\le M^H}}\lambda_q
 \left(\log(j/q)-
 \sum_{\substack{k\mid j/q\\ k<j/D_t}}\Lambda(k)\right),
\]
with $\lambda_q$ as in Section~\ref{shortproof}. For a prime $j$ the
right side is $u_1\log j$, just as on the left. The proof estimates
the logarithm over \emph{all} multiples of $q$ and subtracts a short
divisor sum. If $Z-Y=M$ and $(Y,Z]$ contains no prime, only higher
prime powers contribute to $\Psi(Y,Z)$. The lemma then requires the
weighted deviations for $d>1$ to offset the $d=1$ term up to $o(M)$.
This identity alone gives no contradiction.

\subsection{Choice of coefficients}
All vectors below are restricted to $d\le D$. Let $A=R[b]$, $W=R_{f_W}$.
Divide each of $[0,.03],[.03,.17],[.17,b]$ into $J$ equal intervals.
On $c+y_i<x_d\le c+y_{i+1}$ put
\[
 V(d)=R[y_i](d),\qquad
 E(d)=\one_{.03\le y_i<.17}\big(R[37y_i/36](d)-R[y_i](d)\big),
\]
and take both to be zero elsewhere. Each cell is a difference of
prefixes with the same inner weight. Define
\[
 U=A-V,\qquad a_0=e-U/\beta,\qquad a=a_0-W+E .
\]
For real vectors let
\begin{align*}
 (u,v)_h&=\sum_{d\le D}u_d v_d/d,\qquad z_p=x_p,\\
 \TT(u,v)&=\sum_{\substack{dp^j\le D\\ j\ge1}}\frac{z_p}{dp^j}u_d v_{dp^j},\\
 Q(u,v)&=(u,v)_h-\TT(u,v)-\TT(v,u),\qquad Q(u)=Q(u,u).
\end{align*}
In particular both orientations and every prime power occur.

\begin{proposition}\label{cost}
The harmonic norms of $a$ are bounded in the iterated limit and
\[
 \limsup_{J\to\infty}\limsup_{M\to\infty}Q(a)
 \le .95887568<.9589 .
\]
\end{proposition}
We prove the proposition in Section~\ref{costproof}. The order of
limits permits $O(J^2)$ uses of Lemma~\ref{short} at fixed $J$.
\section{The quadratic cost}\label{costproof}
Write $h=1-\beta$, $\nu_p=z_p/(p-1)$. In this section $\doteq$ allows
an additive $O(1/J)+o_J(1)$, where the second term tends to zero as
$M\to\infty$ at fixed $J$. One-sided comparisons with the same error
are denoted by $\lesssim_*$ and $\gtrsim_*$. In particular the comparison
constant is one.

\subsection{Two whole columns}
Uniformly for $0\le u\le1$,
\[
 \sum_{x_k\le u}m_k=u+O(1/L),\qquad
 \sum_{z_p\le u}\nu_p=u+O(1/L).
\]
Indeed $\mu^2(k)/\varphi(k)$ is the Dirichlet convolution of $1/k$ with a
multiplicative function with local values $1/[p(p-1)]$ at $p$, its
negative at $p^2$, and zero at higher powers. This function has sum one
and finite absolute logarithmic moment. The second estimate follows
from the Mertens estimate for $\sum_{r\le X}\Lambda(r)/r$.
Splitting at $L$ gives $\sum_{p\mid k}\nu_p\ll(1+\log^2 L)/L$
for $k\le M^H$.

Let $\HH_{fg}(t)=\sum_{d\le M^t}R_f(d)R_g(d)/d$ for $|f|,|g|\le1$
supported as in Section~\ref{weights}. For $1/2\le t\le1$ we have
\begin{equation}\label{hh}
 \HH_{fg}(t)=\sum_k m_k\left[(t-x_k)f(k)g(k)+
 \sum_{p\nmid k}\nu_p\big(f(k)g(kp)+g(k)f(kp)\big)\right]+o(1).
\end{equation}
To see this, expand the two products at indices $k,l$. For divisors
$q\mid k,r\mid l$ the harmonic sum runs over multiples of $[q,r]$.
The total remainder is $O(M^{2H-t})$ by the coefficient bound below.
The leading expression for each pair of squarefree indices is
$(tL+\gamma_{\rm E})B(1)+B'(1)$ with $\gamma_{\rm E}$ Euler's constant
and $B(s)=\sum_{q\mid k,r\mid l}\mu(q)\mu(r)qr/[q,r]^s$.
A prime in just one index gives $1-p^{1-s}$, a common prime gives
$1+(p^2-2p)p^{-s}$. Thus $B(1)$ vanishes off the diagonal and
$B'(1)$ vanishes if two or more primes differ. On the diagonal
$B(1)=\varphi(k)$ and $B'(1)/B(1)=-\log k+\sum_{p\mid k}L\nu_p$.
For $l=kp$, $p\nmid k$, we get $B'(1)=\varphi(k)\log p$.
This proves \eqref{hh}. Subtraction at the ends of each cell gives
bounded squared harmonic norms for the moving columns too.

For $g_p(k)=\one_{p\nmid k}g(kp)$ and $g^{(p)}(k)=\one_{p\nmid k}g(k)$,
\[
 R_g(dp^j)=R_{g^{(p)}}(d)-R_{g_p}(d),\qquad
 R_g(d)-R_{g^{(p)}}(d)=\frac{1-p\one_{p\mid d}}{p-1}R_{g_p}(d).
\]
These identities also hold when $p\mid d$. In the shifted sums,
$p\le L^{40}$ costs $O_J(\log(2L)/L)$ and $j\ge2$ costs $O_J(1/L)$
by \eqref{hh} at $t=1$ and Cauchy--Schwarz. For larger primes the
second difference has squared harmonic norm $O(L^4/p)$, using
$|R_{g_p}(d)|\ll\tau(d)$, $\tau(pm)\le2\tau(m)$ and $\tau^2\le\tau_4$.
Here $\tau_i$ counts ordered factorizations into $i$ factors, $\tau=\tau_2$.

Sum the product of the two differences $R_f(d)-R_f(dp^j)$ and
$R_g(d)-R_g(dp^j)$ with weight $z_p/(dp^j)$ over $dp^j\le D$.
The two unshifted and doubly shifted terms together give
$\beta\HH_{fg}(\beta)+o(1)$ by Mertens' estimate and
$\sum_{r\mid d}\Lambda(r)=\log d$. Hence
\[
 Q(R_f,R_g)=h\HH_{fg}(\beta)+
 \sum_{z_p\le H}\frac{z_p}p\HH_{f_p g_p}(\beta-z_p)+o(1).
\]
In the latter sum set $k'=kp$. The multiplier of the row at $k'$
is $\sum_{p\mid k'}z_p(1-1/p)=x_{k'}+o(1)$.
Consequently the rule for $Q$ is to multiply each row in
\eqref{hh} at $\beta$ by $h+x_k$, using the smaller index for
neighbours. Directly $Q(e,R_f)=\sum_k m_k(h+x_k)f(k)+o(1)$.

\subsection{One moving column}
In both orientations we may now restrict the shift to $j=1$.
Indeed, for fixed $J$ the shifted columns on each cell have bounded
harmonic norm by the identities above and \eqref{hh} at $t=1$.
Thus the contribution of all higher powers is bounded in absolute
value by
\[
 O_J\left(\sum_p\sum_{j\ge2}\frac{z_p}{p^j}\right)
 =O_J\left(\frac1L\sum_p\frac{\log p}{p(p-1)}\right)=O_J(1/L).
\]
This estimate is made before splitting the primes at $M^H$.
Write $G$ for a column with cell weight $g_t$ at $t=x_d$ on $(c,\beta]$.
We claim
\begin{equation}\label{moving}
 Q(R_f,G)\doteq\int_c^\beta\sum_k m_k g_t(k)
 \left[(h+x_k)f(k)-\sum_{\substack{p\nmid k\\z_p>\beta-t}}\nu_p f(kp)\right]\dd t.
\end{equation}
For $\TT(R_f,G)$, use the target coordinate $t$. When $z_p\le H$,
the source coordinate is $t-z_p>c-H>1/2$. Cell subtraction in \eqref{hh}
gives the integrand $\sum_k m_k f(k)(H g_t(k)-\sum_{p\nmid k}\nu_p g_t(kp))$.
For $z_p>H$ sum over primes first. On a cell $(l,r]$ their weight
at $d$ is $\int_l^r\one_{x_d+H\le t}\dd t+O(1/L)$.
This gives $\HH_{f g_t}(t-H)$ inside the integral, including $d=1$.
It cancels the term in $g_t(kp)$.
For $\TT(G,R_f)$ use the source coordinate $t$ and $z_p\le\beta-t$.
The integrand is
$\sum_k m_k g_t(k)((\beta-t)f(k)-\sum_{p\nmid k,\,z_p\le\beta-t}\nu_p f(kp))$.
Subtracting both orientations from the inner product proves \eqref{moving}.

\subsection{All cross terms}\tagref{2}
Put $v=b^2/2$ and
\[
 I(F)=\int_{.03}^{.17}\int_y^{37y/36} F(u,y)\dd u\dd y,\quad
 D_E=I(1)=7/18000,\qquad i=I(u).
\]
Set $m=\sum m_k f_W(k)$, $X_W=\sum m_k x_k f_W(k)$, $P=hm+X_W$ and
\[
 (S,Z_W)=\sum_{x_k\le b}m_k(1,x_k)\sum_{p\nmid k}\nu_p f_W(kp).
\]
With the error convention above, the upper triangle of $Q$ is
\[
\begin{array}{c|ccccc}
 &e&A&V&E&W\\ \hline
 e&1&hb+v&-v&-D_E&P\\
 A&&h\beta b+v&hv&hD_E+i&hS+Z_W\\
 V&&&v&-bD_E+i&-bS+Z_W\\
 E&&&&\le1.28D_E&\ge-\delta D_E\\
 W&&&&&\le(\beta-.2+2\delta)P
\end{array}
\]
Here are details for the cell boundaries. Replace the left grid point
by $y=t-c$ at a cost $O(1/J)+o_J(1)$ by the two mass estimates.
For $A,V$ the remaining prime length in \eqref{moving} is $y-u$ for
$u=x_k\le y$. For $A,E$ it vanishes. From $V$ to $V$ the two target
indicators at $u$ and $u+z$ agree since $u+z\le y+z$, and from $V$
to $E$ both vanish. From $E$ to $V$ the surviving length is $b-u$.
From $E$ to $E$ the shifted indicator equals one for $0<z<.17-y$,
the unshifted one only for $z<u-y$ in this range. This yields
$Q(E)\doteq D_E+2I((.17-u)_+)$.
For $V,W$, $z_p>.2-u>b-y$ whenever $u\le y$ and $f_W(kp)=1$.
For $E,W$ the negative term has available length at most $\delta$.
Each neighbour inside $W$ has $z_p\le\delta$, giving the last entry.

\begin{proof}[Proof of Proposition~\ref{cost}]
Combining entries gives $Q(e,U)\doteq b(1-c)$, $Q(U)\doteq\beta b(1-c)$,
$Q(U,W)\doteq(1-c)S$, $Q(U,E)\doteq(1-c)D_E$.
Hence $Q(a_0)\doteq1-b(1-c)/\beta<.960001$ in the limit.
The identity $m_k\nu_p=m_{kp}z_p$ for $p\nmid k$ gives $S\le X_W$.
Removing indices having a factor $p>M^{.17}$ costs at most
$\sum_{.17<z_p\le H}(\delta+O(1/L))/(p-1)$ in mass. Thus
$m\ge\delta(1-\log(H/.17))+o(1)\ge .8\delta+o(1)$.
Since $X_W\ge.2m$ and $2(1-c)/\beta<.4$,
\begin{align*}
 2Q(a_0,W)-Q(W)&\gtrsim_* (2-\beta+.2-2\delta)P-.4X_W
 \ge .1578m,\\
 -2Q(a_0,E)+2Q(W,E)-Q(E)&\gtrsim_*
 (2+2(1-c)/\beta-2\delta-1.28)D_E .
\end{align*}
The lower limits are at least $.00069432$ and $.000431$, respectively.
The sign of $Q(W,E)$ requires its lower bound. Subtracting both savings
from $.960001$ gives $.95887568$ as asserted.
\end{proof}
\section{Short intervals and the exterior estimate}\label{shortproof}
We describe the reduction to finite estimates, using the uniform
bounds proved in the companion. The asymmetric case with one unit
vector is the one that requires the most care.

\subsection{Divisor expansion}
For a prefix $u$ at $t$, write $D_t=M^t$. Then
\[
 u_d=\one_{d\le D_t}\sum_{q\mid d}\lambda_q,\qquad
 \lambda_q=\frac{\mu(q)q}{L\varphi(q)}
 \sum_{(\ell,q)=1}\frac{\mu^2(\ell)}{\varphi(\ell)}f(q\ell).
\]
For squarefree $q$, use $q/\varphi(q)=\sum_{r\mid q}1/\varphi(r)$.
The map $(r,\ell)\mapsto r\ell$ is injective since $r=(q,r\ell)$.
The mass bound gives $\lambda_q\ll1$. This also justifies the
remainder in \eqref{hh}, since the error for each ordered divisor
pair, after division by its least common multiple, is $O(M^{-t})$.

For $j$ in $(Y,Z]$ and $rq\mid j$, summing $\Lambda(k)$ over all
$k\mid j/(rq)$ gives $\log(j/(rq))$. To impose $d\le D_t$ subtract
the terms with $rk<j/D_t$. One can use $rk\le Y/D_t$ in this
subtraction. Equality at $Y/D_t$ belongs to the subtraction. The
discrepancy involves $O(1+M^{1-t})$ values of $rk$ and $O(1)$ multiples
of each $qrk$ per $q$. Even using $q\le M^H$ this is $o(M)$ with
all divisor multiplicities. Replacing $\log j$ by $\log Y$ costs
$M^{o(1)}$ by counting the actual hits.

Take the length terms of these floor differences. With
$\Delta(v)=\sum_{k\le v}\Lambda(k)/k-\log v+\gamma_{\rm E}$ they give
\[
 \frac{Z-Y}{rq}\left(\log(D_t/q)+\gamma_{\rm E}
                     -\Delta(Y/(rD_t))\right)
\]
before multiplication by $v_r\lambda_q$. The first two terms recover
the main term of \eqref{pair}, up to $O(M^{1-t+H+o(1)})$.
The last term is independent of $q$ inside the parentheses. Since
$\sum_q\lambda_q/q=f(1)/L$ by M\"obius inversion and
$\sum_r|v_r|/r\ll\sqrt L$ by \eqref{hh}, the boundedness of $\Delta$
suffices. Here $Y/(rD_t)\gg M^{2-2\beta}$. The resulting error is
$O(M/\sqrt L)$.

\subsection{The floor estimates used in the proof}\tagref{1}
Put $R(j)=\lfloor Z/j\rfloor-\lfloor Y/j\rfloor-(Z-Y)/j$.
We use the uniform reduction \texttt{Sharp.unit\_iff\_short}
in \modu{UnitReduction}. It suffices to show
\begin{equation}\label{floors}
 \sum_q\lambda_q\sum_{D<k\le Y/D_t}\Lambda(k)R(kq)=o(M).
\end{equation}
The reduction groups equal products in the two floor remainders
with arguments $rq$ and $rqk$. For a second prefix the bound for
the resulting tail in \texttt{double\_bound} is
$176000000000L^6M^{.98}$. For $v=e$ the part above $D$
is exactly \eqref{floors}. Keeping this part avoids applying the
two-prefix estimate to a point mass.

\begin{lemma}[Unit column]\label{unitcol}
Put $\rho=10^{-12}$ and $\mathcal B=M^{\rho/10^6}$. For all sufficiently
large $M$, the absolute value of the sum in \eqref{floors} is at most
$\mathcal B^{140}M^{1-\rho}$, uniformly over the endpoints of
Lemma~\ref{short} and all three families of prefixes.
\end{lemma}

\begin{proof}
Apply \texttt{all\_tags} in \modu{ShellCompletion} followed by
\texttt{bill\_bound} in \modu{UnitProved}. The additional condition in
\modu{ThinRegime} holds uniformly: $MD_t/Y\le2M^{\beta-1}\to0$.
The strict gap $1-\beta$ thus makes $M$ smaller than $Y/D_t$
uniformly. It also gives $Y/(rD_t)\to\infty$ in the length term
above. Neither argument allows us to set $\beta=1$.
\end{proof}
Since $140/10^6<1$, the bound is $o(M)$, proving Lemma~\ref{short}
by the reduction above. We detail how the estimates in
Lemma~\ref{unitcol} account for the truncations and multiplicities.

\subsubsection*{From the floor error to reciprocal phases}
Put $\psi(v)=v-\lfloor v\rfloor-1/2$, including at integers.
Thus $R(kq)=\psi(Y/(kq))-\psi(Z/(kq))$. For a positive integer $J_0$
use the same polynomial at both endpoints:
\[
 S_{J_0}(v)=-\sum_{j=1}^{J_0}
 (1-j/J_0)\frac{\sin(2\pi jv)}{\pi j},\qquad
 F_h(v)=h^{-1}\left|\sum_{\nu=0}^{h-1}\e^{2\pi i\nu v}\right|^2 .
\]
The error $|\psi(v)-S_{J_0}(v)|$ is at most
$512J_0^{-1}(1+\sum_{h\le J_0} F_h(v)/h)$
(\modu{JumpKernel}, \modu{Sawtooth}). This positive error is needed
even if one endpoint is an exact multiple of $kq$.
On a product block $P\le kq<2P$, the oscillating part therefore
comes from differences at $X=Y,Z$ of sums of the form
\[
 \sum_q\lambda_q
 \sum_{\substack{D<k\le Y/D_t\\P\le kq<2P}}
 \Lambda(k)\exp(2\pi i jX/(kq)).
\]
The product boxes below already enforce this range, so no extra
cut at $2P$ is needed. With $P$ denoting their lower scale, take
$J_0=\max(1,\lfloor P M^{-1+\alpha}\rfloor)$, $\alpha=10^{-10}$.

To see the cost of the jumps, first count each product once.
Writing $V_0=X/P$, the second derivative test on an interval in
$[P,2P]$ bounds the sum with phase $jX/n$ by
$O(\sqrt{jV_0}+P/\sqrt{jV_0})$ for $j\ge1$.
Expanding $F_h$ and summing the triangular coefficients hence gives
\[
 \sum_{P\le n<2P}|\psi(X/n)-S_{J_0}(X/n)|
 \ll \frac{1+\log J_0}{J_0}
 (P+J_0^{3/2}\sqrt{V_0}+P\sqrt{J_0/V_0}).
\]
For $J_0\ge2$ we have $J_0\asymp PM^{-1+\alpha}$ despite rounding.
Since $X\asymp M^2$, the last term after division by $J_0$ is
$P/\sqrt{J_0 V_0}\asymp PM^{-(1+\alpha)/2}$. Using $P\le M^{1.21}$ gives
\[
 \ll (1+\log J_0)
 \left(M^{1-\alpha}+M^{(1+\alpha)/2}+M^{.71-\alpha/2}\right).
\]
For $J_0=1$ the pointwise bound gives $O(P)=O(M^{1-\alpha})$ directly.
The bound $P\le M^{1.21}$ follows from $kq\le 2M^{2-t}q$
and the three support conditions. The divisor multiplicities below
cost $M^{o(1)}$ and are restored only after this absolute estimate.
See \modu{JumpSum} and \modu{SawBlock}.

\subsubsection*{The convolution and the two divisor indices}
We use a sevenfold version of Heath-Brown's identity \cite{HB}.
Let $A_s(m)=\mu(m)\one_{m\le M^{1/5}}$ and let $B_s=e-A_s*\mathbf1$
under Dirichlet convolution, with $\mathbf1$ the constant function.
For $k\le 2M^{1.2}$ and $M$ sufficiently large,
\[
 \Lambda(k)=\left(A_s*\sum_{i=0}^6 B_s^{*i}*\log\right)(k).
\]
Indeed $B_s$ vanishes up to $M^{1/5}$, so its seventh convolution
power vanishes here. There are at most $127$ signed terms with at
most fourteen coordinates. The untruncated coordinates have
constant or logarithmic weight.

For $W$ fix $\ell$ with $P^+(\ell)\le M^{.17}$ in the divisor expansion. If $q\le M^{.04}$ take
$(r,s)=(q,1)$. Otherwise multiply its prime factors in decreasing
order until the product $r$ first exceeds $M^{.04}$ and write $q=rs$.
Both pieces are at most $M^{.17}$. For a single prime this follows
from smoothness, for a longer prefix from $r\le M^{.08}$, and for
the suffix from $H-.04<.17$. In the second case the inequalities
$r/P^-(r)\le M^{.04}<r$ and $P^-(r)>P^+(s)$ encode the unique cut,
where $P^-$ denotes the least prime factor. We keep $(rs,\ell)=1$
and $M^{.2}<rs\ell\le M^H$. The two factors carry
$\mu(r)r/\varphi(r)$ and $\mu(s)s/\varphi(s)$. The remaining mass
$\sum_{\ell\le M^H}m_\ell$ is bounded.

\subsubsection*{Which product is truncated?}
The distinction between $k$ and $kq$ in \eqref{floors} persists
through the grouping. Write $\mathbf m=(m_i)_{i\in I}$ for the at most
sixteen coordinates, using the two divisor indices $r,s$ (or $q,1$)
and the convolution coordinates. For $J'\subseteq I$ let
$\Pi_{J'}=\prod_{i\in J'}m_i$ and let $G$ index the convolution
coordinates. Then $\Pi_G=k$ and $\Pi_I=kq$. Put
$N_0=\lfloor D\rfloor$ and $T_0=\lfloor Y/D_t\rfloor$.
After separating the conditions on the divisor indices, a box has sum
\[
 \sum_{\mathbf m}\left(\prod_{i\in I}u_i(m_i)\right)
 \one_{N_0<\Pi_G\le T_0}\,R(\Pi_I).
\]
Each tuple occurs with its own weight. Even when $\Pi_I$ is fixed,
$\Pi_G$ can vary.

Write the product of all lower scales as
$P_0=M^{1+d}$ and take $\alpha=10^{-10}$. Logarithmic boxes of width
$(\log 2)/32$ keep every subproduct within a factor $\sqrt2$
of its lower scale. Here $\rho=\alpha/100$.
For sufficiently large $M$, $\tau(n)\le\mathcal B$ for $n\le M^4$.
In particular a fixed product $n$ has at most $\mathcal B^{16}$
ordered representations in any group, since every coordinate divides
$n$. Products below $M^{.99}$ admit direct counting.
One seeks a group of scale $R_0$ whose exponent lies between
$d_0+\alpha$ and $1-3d_0-\alpha$, $d_0=\max(.1,d)$.
Then $A'=P_0/R_0\le M^{1-\alpha}$ and
$R_0(A')^{3/4}\le M^{1-\alpha/4}$. These are the two bounds needed
by the bilinear estimate in \modu{Bilinear}.

\subsubsection*{The saving for a split}
After normalizing both weights
to modulus at most one, a frequency block $K_0\le j<2K_0$, $j\le J_0$, has the form
\[
 \frac{1}{K_0}\sum_{n\asymp A'}a_n\sum_{j,r}b_{j,r}
 \left(\exp(2\pi i jZ/(nr))-\exp(2\pi i jY/(nr))\right),
 \qquad r\asymp R_0 .
\]
The coefficient $K_0(1-j/J_0)/(\pi j)$ is absorbed in $b_{j,r}$.
Let $F_0=K_0M^2/(A'R_0)$. For $0<w\le1$ the squared modulus of this block is
bounded, up to an absolute constant, by
\[
 \min(1,F_0/M)^2\left\{
 \frac{(A')^2R_0}{K_0w}(1+\log(2K_0))+
 (A'R_0)^2\left(\frac{\sqrt{F_0w}}{A'}+\frac1{\sqrt{F_0w}}\right)
 \right\}.
\]
Here is the counting argument. Bin $j/r$ at width $wK_0/R_0$
and apply Cauchy--Schwarz over $n$ and the $O(1/w)$ bins.
Equal fractions give $O(K_0R_0(1+\log(2K_0)))$ ordered pairs
by summing over their reduced numerators and denominators.
For fixed $(j,r)$, the number with
$0<|jr'-j'r|\le B_0$ is $O(B_0)$ since the determinant is a multiple
of $(j,r)$ and each admissible value has $O((j,r))$ solutions.
On a dyadic determinant range of size $B_0$ the second derivative
test in $n$ costs $O(\sqrt{G_0}+A'/\sqrt{G_0})$,
$G_0=M^2B_0/(A'R_0^2)$. Summing up to $B_0\ll wK_0R_0$ gives the
second term. For $F_0<M$ integrate the derivative in $X$ from
$Y$ to $Z$ before applying these bounds. The extra factors $j/r$
and $1/n$ separate, giving $O(F_0/M)$ since $Z-Y\le M$.

Set $U_0=M^{\alpha/16}$ and $w=\min(1,U_0^4A'/F_0)$.
The displayed square is then
\[
 \ll (M^2/U_0^4+MA')(1+\log(2K_0))+U_0^2 R_0^2 (A')^{3/2}.
\]
Indeed, when $F_0w=F_0$ use $\min(1,F_0/M)^2\le F_0/M$ for
the diagonal and the inverse square root. The two size bounds give
$U_0^4 A'\le M$ and $U_0^6 R_0^2 (A')^{3/2}\le M^2$.
Thus each block costs $O(MU_0^{-2}\sqrt{1+\log(2K_0)})$.
Both frequency signs and $O(L)$ blocks preserve a power saving.
See \modu{PairPrice} and \modu{OptimalBins}.

For comparison, \modu{SplitScales} allows room for rounding the
two subproducts by taking $U_0=M^{\alpha/32}$. On a dyadic rectangle
of lower product scale $\widetilde P$, \modu{UniformBlock} uses direct
counting for $\widetilde P\le M^{.98}$ and the cutoff
$\lfloor\widetilde P M^{-.98}\rfloor$ otherwise. For weights bounded
by one, this gives $O(L^2M^{1-\alpha/16})$ including both endpoint
errors. Both choices suffice since $\rho=\alpha/100$.
The separate free-coordinate estimate in \modu{FloorCharge} retains
the cutoff $\lfloor P_0 M^{-1+\alpha}\rfloor$.

\subsubsection*{Restoring a cut across two groups}
Suppose a kernel on two finite sets has bilinear sum bounded by $E_0$
for every pair of real weights bounded by one in modulus.
A restriction $f(u)<g(v)$ costs at most $k_* E_0$ if the first set
has fewer than $2^{k_*}$ elements. To see this, give $f(u)$ the rank
counting first-set values strictly below it, with multiplicities.
Give $g(v)$ the rank from the same list. Strict comparison of these
ranks is equivalent to the original comparison, including ties.
At the first differing binary digit, the common prefix labels disjoint
row sets and disjoint column sets. Assign an independent random sign to each
prefix, using the same sign on its row and column sets. Averaging
retains exactly the terms with matching prefixes,
so that all rectangles at this digit together cost at most $E_0$.
Sum over the digits. This is the estimate of \modu{MaskRank}.

For a split $I=I_1\sqcup I_2$, put $f_1=\Pi_{G\cap I_1}$ and
$f_2=\Pi_{G\cap I_2}$. If $T_0>N_0$, subtract the two comparisons
$N_0/f_1<f_2$ and $T_0/f_1<f_2$. Otherwise the sum is empty.
Thus the interval costs at most $2\lceil100L\rceil E_0$ by
\modu{GateNorm} and \modu{RankCost}. The bound $E_0$ for arbitrary
weights on tuples follows by collecting the two products separately,
using the representation bound on each side and then the bilinear
estimate. This order of argument retains the two labels when the
comparisons are made. For the smooth column, on a dyadic block
$a\le r<2a$ one may first remove $as>M^H$, where the original
weight vanishes. The remaining rectangle has $rs\le 2M^H$.
The strict prime order costs one comparison and the interval for
$rs\ell$ costs two more, giving a factor at most
$2\lceil100L\rceil^2$ by \modu{ShellBlock}.

\subsubsection*{When there is no admissible split}
Call a coordinate small if its lower exponent is below $d_0+\alpha$
and large if it exceeds $1-3d_0-\alpha$. Without a split every
coordinate belongs to one of these classes.

If no group qualifies and $d\le .1999995$, the sum of the small
exponents is below $d_0+\alpha$: at its first crossing it would be
at most $2(d_0+\alpha)<1-3d_0-\alpha$. For larger $d$ the ordinary
prefix is excluded by $d\le1-t+x_q+O(1/L)$. In the enlarged prefix
or the smooth case we can start with a small coordinate of exponent
between $.02997$ and $.17473$, using $q$ or the chosen $r$.
Adding any other small coordinate still leaves a small sum, since
$d\le.20561$ and the intermediate interval is excluded. Each such
other coordinate therefore has exponent below $d+\alpha-.02997$.
At a first crossing we would have at most
$2(d+\alpha)-.02997<1-3d-\alpha$, again impossible.

The large coordinates are free, since the truncated M\"obius
coordinates and divisor indices have exponents at most $H$.
Choose the shortest large coordinate, of scale $N$, and put
$Q_0=P_0/N=M^\sigma$. If there is only one large coordinate,
$\sigma<d_0+\alpha\le.21$. For a fixed remaining product
$r\asymp Q_0$ and endpoint $X\in\{Y,Z\}$, apply the sawtooth
prefix estimate of \modu{FreeRange} with parameter
\[
 W_0=\max\{1,(X/r)^{1/3},(2N)^{3/2}(X/r)^{-1/2}\}.
\]
Indeed $X/r\le W_0^3$ and $(2N)^3\le W_0^2X/r$.
It bounds the sum of $\{X/(rm)\}-1/2$ on any integer subinterval
of $[N,2N)$ by $O(L^2 W_0)$ by subtraction of two prefixes.
Taking the difference at $Y,Z$ and summing over $r$ costs
\[
 M^{o(1)}\big(Q_0+M^{2/3}Q_0^{2/3}+P_0^{3/2}/M\big)\ll M^{.9},
\]
including divisor multiplicities and partial summation for a
logarithmic weight. This estimate also allows the actual interval
cut out by $N_0<k\le T_0$ at fixed remaining coordinates.

Now suppose there are at least two large coordinates. Then $d>.1$,
since for $d\le.1$ their exponents alone would sum to more than
$1+d$. Let $w$ be the sum of the lower exponents of the factors of $q$.
They are all small, so the shortest large coordinate has exponent
at most $(1+d-w)/2$. Another large coordinate remains in $Q_0$.
Consequently, before regrouping,
\[
 \sigma\ge(1+d+w)/2,\qquad 1-3d-\alpha<\sigma<4d+\alpha .
\]
Even with $w=0$ the two lower bounds give $\sigma\ge4/7-\alpha$.
For $d\le.1999995$ they give $\sigma-18d+3\ge(7-35d)/2$ and
$\sigma-3d\ge(1-5d)/2$. For $d>.1999995$ use
$w\ge d+t-1-O(1/L)$, with $d\le1-c+y/36+O(1/L)$ in the enlarged
case and $d\le1-\beta+H+O(1/L)$ for $W$. The margins after regrouping are
\[
 .57<\sigma<.83,\qquad \sigma-18d+3>8\cdot10^{-6},\qquad
 \sigma-3d>10^{-6}.
\]

\subsubsection*{The price of freezing one coordinate}
In the several-coordinate case the other coordinates must be
summed with a weight independent of the free variable. For a free
coordinate $m\in[N,2N)$, form at most $2M^\rho$ pieces of relative
width at most $M^{-\rho}$. Replace $m$ by the first integer of its
piece only in $\Pi_G$ in the indicator. Both $u_i(m)$ and $R(\Pi_I)$
retain the actual integer $m$. If the indicator changes, the actual
$k$ lies in one of the two intervals
$(x,x(1+M^{-\rho})]$ with $x=N_0$ or $T_0$.
Both endpoints are in $[M^{.9},M^{1.3}]$ for large $M$.

The estimate in \modu{EdgePrice} is
\[
 \sum_{x<k\le x(1+M^{-\rho})}\ \sum_{1\le q\le M^2}|R(kq)|
 \le 26\mathcal B M^{1-\rho}.
\]
In the count of actual hits, a multiple of $k$ contributes at most
$\tau(j)$ choices of $q$ if that multiple is $kj$. For $x\le M$,
sum $(Z-Y)/k+1$ over the short range of $k$. For $x>M$, count $j$
first in $(Y/(x(1+M^{-\rho})),Z/x]$, of length
$O(M^{2-\rho}/x)$, with $O(x/M)$ possible $k$ per $j$.
The length term in $R$ is bounded by the harmonic sum in $q$.
After restoring the ordered representations and weights,
\modu{FrozenSum} bounds the total change by
$\mathcal B^{34}M^{1-\rho}$. The two strips cover the errors from
all pieces at once, so no extra factor $M^\rho$ occurs here.

\subsubsection*{Frequencies in the case of several large coordinates}
We return to the two inequalities involving $\sigma$. Both endpoints use the same truncation
$\lfloor P_0M^{-1+\alpha}\rfloor$. In a block $j\asymp K_0$ the
reciprocal phases have the form $jY/(qm)$ or $jZ/(qm)$ with
$q\asymp Q_0$, $m\asymp N$ (here $q$ denotes the regrouped index).
At low frequency taking the endpoint difference first gains the
factor $O(K_0M/P_0)$. In the square, closeness of $j/m,j'/m'$
is measured by the integer $jm'-j'm$. Zero determinant has
$O(K_0N\log(2K_0N))$ representations. At high frequency the nonzero
determinants are grouped along short integer directions.
On a segment of fixed determinant sign, write $m,m'$ and
$D'=|jm'-j'm|$ as affine functions of the line parameter.
Take $m,m'\in[N,2N]$, $D'\in[B_0,2B_0]$ with $4B_0/(K_0N)$ sufficiently
small. Normalize the direction by
$T\max(|\dot m|/N,|\dot D'|/B_0)=1$, where dots denote slopes.
For $T\ge1$, $C>0$ and $C\sqrt{B_0}/N\asymp S^6$, $S\ge1$,
the sum with transformed phase $\pm C\sqrt{D'/(mm')}$ costs
\[
 \ll (\|a\|_\infty+\operatorname{Var}a)
       (S\sqrt{T}+T/S)
\]
for amplitude $a$ on the segment. Here we invoke the line estimate
of \modu{ShortSegment} with partial summation as in \modu{WeightedLine}.
Summing over directions and including the nonstationary remainder
gives the following contribution to the squared bound divided by $P_0^2$:
\[
 \ll M^{2\alpha+o(1)}
 \left(M^{-(1+2d)/4}Q_0^{-1/12}+Q_0^{-2/3}\right)
 + M^{o(1)}Q_0^{-2}.
\]
Compared with $M^{-2d}$, the first two exponent margins before
$2\alpha$ are $(\sigma-18d+3)/12$ and $2(\sigma-3d)/3$.
See \modu{ExponentBudget} for the exponent comparisons, including
the zero determinant, and \modu{HighTower} for the high-frequency sum.

More precisely, for a row weight bounded by $U_1$ and the constant weight $1$
on the free coordinate over an integer subinterval, \modu{FloorCharge} gives
$O(U_1 L^2 M^{1-\alpha/2})$ in this range, including the jumps
at both endpoints and both frequency signs. Partial summation handles the logarithmic weight.
The loss $O(M^\rho)$ from the pieces leaves a saving since
$\alpha/2-\rho>\rho$. The one-large-coordinate and multiple-coordinate
bounds are combined with the strip estimate in \modu{FreeSum}.

For the complete bounds we use
\modu{FrameTotal}, \modu{FineTotal} and \modu{ShellCompletion}.
With $\rho=10^{-12}$, the successive bounds
are $\mathcal B^{100}M^{1-\rho}$ per box, $\mathcal B^{132}M^{1-\rho}$ after summing
boxes, and $\mathcal B^{140}M^{1-\rho}$ including the expansion, ordering,
two product cutoffs and $\ell$ sum. The last bound, proved for
\eqref{floors} in \modu{UnitProved}, is $o(M)$.
This accounts for the exponent in Lemma~\ref{unitcol}.

\subsection{The exterior regions}\tagref{3}
We also use the following estimate for every fixed $\epsilon>0$
and all sufficiently large real $y$:
\begin{equation}\label{wing}
 \pi(y+\sqrt y)-\pi(y)\le(36/11+\epsilon)\sqrt y/\log y .
\end{equation}
The constant agrees with Iwaniec \cite[p.~121, Theorem~14 and the calculation following it]{Iwaniec} and \cite[(1.11)--(1.12)]{CMS}.
At $\theta=1/2$ the exponent pair $(1/2,1/2)$ gives
$\eta=5\theta/3-2/9=11/18$ and $2/\eta=36/11$.
We use the proof of \texttt{Rosser.short} in \modu{OuterProved}. For $y=M^2$ its
upper sieve uses level parameter $621L/500$ and the product
$V(n)=\prod_{p\le n}(1-1/p)$. The height of a prime is
$(9/16)/V(p-1)$. For primes in decreasing order, at each odd position
the sum of preceding heights plus $121/40$ times the current height
must be at most the level parameter. The main term in units of
$M/L$ is bounded by $(361/100)(9/16)/(621/500)<18/11$.
The two ranges in the remainder estimate have upper bounds
$M^{.994}$ and $M^{.251}$, with error $O(L^C M^{.999})$ for a
fixed $C$. This gives \eqref{wing} since $\log y=2L$.
\section{Insertion on the zeros}\tagref{4}
Let $F$ be a real even Schwartz function with smooth compactly supported
Fourier transform $w(v)=\FT F(v)=\int_\R F(t)\e^{-2\pi itv}\dd t$.
We may take $\operatorname{supp}w\subseteq[-6,6]$ as in
\modu{ThinTest}. This suffices for the polygon supported in $[-5,5]$
after smoothing with a kernel supported in $[-1,1]$.
Fix $0<a_1<a_2$, put $x=M^2$, $T=M/(a_1L)$ and $X=x\e^{1/T}$.
Define
\[
 f(u)=w(T(u-\log X)),\quad
 \widehat f(t)=\int_\R f(u)\e^{itu}\dd u
 =T^{-1}X^{it}F(t/(2\pi T)),\quad
 P(t)=\sum_{d\le D}a_d d^{-1/2-it}.
\]
Sum over both signs of the ordinates $\gamma$ of nontrivial zeros
$1/2+i\gamma$, counting multiplicity. We use \cite{OAI} for their
reality. For smooth $g$ compactly supported in $(0,\infty)$ the
explicit formula \cite{CMS,Zeta} in this normalization reads
\begin{equation}\label{explicit}
 \sum_\gamma\widehat g(\gamma)=
 \int_\R g(u)\left(\e^{u/2}-\frac{\e^{-5u/2}}{1-\e^{-2u}}\right)\dd u
 -\sum_{m\ge2}\frac{\Lambda(m)}{\sqrt m}g(\log m).
\end{equation}
Indeed evenization gives half of each prime direction. On $u>0$
the gamma factor contributes $-\sum_{j\ge0}\e^{-(2j+1/2)u}$,
whose first term cancels the pole term $\e^{-u/2}$.

\subsection{Products}
We first show
\begin{equation}\label{insert}
 \sum_\gamma\widehat f(\gamma)
 =\sum_\gamma\widehat f(\gamma)P(\gamma)^2+o_J(L).
\end{equation}
Expand $P^2-1$ in pairs drawn from the prefixes and $e$. Only the pair
$(e,e)$ has been removed. In particular all occurrences of index one
inside a prefix remain. For a product $r=dl$ use
$g(u)=r^{-1/2}f(u+\log r)$ in \eqref{explicit}. On its support
$\e^u\asymp M^2/r\gg M^{2-2\beta}$. The positive pole gives
$r^{-1}\int f(v)\e^{v/2}\dd v$, and the prime term has the weight
$f(\log(rm))/\sqrt{rm}$. After summing a pair of columns, its main
term from \eqref{pair} cancels the pole exactly by change of variables.
Indeed, the physical support has length $O(ML)$, covered by $O(L)$
intervals of length at most $M$. The supremum plus variation of
$f(\log v)/\sqrt v$ is $O(1/M)$. Partial summation with arbitrary
subinterval endpoints therefore gives $o_J(L)$ in total.
The remaining integral costs $O(LM^{-6}r^2)$ per pair.
All coefficients are $M^{o(1)}$ for fixed $J$, so the sum is
$O(M^{-6+6\beta+o(1)})$. This proves \eqref{insert}.

\subsection{Ratios}
We give the majorant construction of \modu{MajorantProof}.
For $0<d\le1$ define
\[
 E_d(t)=|F(t)|+\int_{t-d}^{t+d}|F'(u)|\dd u .
\]
Then $E_d(t-v)\ge|F(t)|$ for $|v|\le d$ by the fundamental theorem
of calculus, and $\int E_d=\norm F_1+2d\norm{F'}_1$ by Tonelli.
All absolute moments of $E_d$ are finite.

Choose a nonzero real even smooth bump $\psi$ of compact support
and put $K=|\FT\psi|^2$. Its Fourier transform is a smooth compactly
supported autocorrelation. For $s>0$ set
\[
 b_s=\int_{-d/s}^{d/s}K(v)\dd v,\qquad
 K_s(v)=\frac{K(v/s)}{s b_s},\qquad \mathcal H=K_s*E_d .
\]
At fixed $d$, $b_s\to\int K>0$ as $s\downarrow0$. For small $s$,
$\int_{-d}^d K_s=1$, so positivity gives
\[
 \mathcal H(t)\ge\int_{-d}^d K_s(v) E_d(t-v)\dd v\ge |F(t)|,\qquad
 \int\mathcal H=\frac{\int K}{b_s}
       \left(\norm F_1+2d\norm{F'}_1\right).
\]
Given $\epsilon>0$, choose $d$ first and then $s$ so that the last
expression is at most $\norm F_1+\epsilon$. The moment bounds make
$\FT E_d$ smooth. Hence $\FT\mathcal H=(\FT K_s)(\FT E_d)$ is smooth
and compactly supported. In particular $\mathcal H$ is real and even
on the real axis and extends to an entire function rapidly decreasing
in each fixed horizontal strip.

By \eqref{insert} and reality of the ordinates,
\[
 \left|\sum_\gamma\widehat f(\gamma)\right|
 \le T^{-1}\sum_\gamma\mathcal H(\gamma/(2\pi T))
                       P(\gamma)P(-\gamma)+o_J(L).
\]
Apply the two-sided explicit formula \cite[Lemma~6]{CMS} to this last test. A prime power
$m$ in one direction requires $|\log(md/l)|\le C_{\mathcal H}/T$,
where $d,l\le D$. Since $D/T=o(1)$ this forces $md=l$.
Now $1/\sqrt{mdl}=1/(md)$, so the two prime directions contribute
$-2L\TT(a,a)\int\mathcal H$. The poles cost
$O_{\mathcal H}(D\sqrt{1+L}\,(a,a)_h/T)=o_J(1)$.
For the archimedean term use
$\log T+O(1)+\log^+(|t|/T)$ as an upper bound for the logarithmic
factor. The constant part selects $d=l$ by the same separation.
For the tail, integrating the off-diagonal exponentials and using
$|\log(d/l)|^{-1}\le D/|d-l|$ gives
\[
 \int_{-R}^R|P(t)|^2\dd t\ll (R+D\log(2D))(a,a)_h .
\]
Summing at $R=2^jT$ costs $O_{\mathcal H,J}(1)$ after scaling, since
$DL=o(T)$. Thus the upper bound is $LQ(a)\int\mathcal H+o_J(L)$.
First let $M\to\infty$ with the majorant and grid fixed, then let
$\epsilon\downarrow0$ and $J\to\infty$. Proposition~\ref{cost} gives
\begin{equation}\label{zeros}
 \limsup_{x\to\infty} L^{-1}\left|\sum_\gamma\widehat f(\gamma)\right|
 \le .9589\norm F_1 .
\end{equation}

\section{From an empty interval to the bound}
Suppose that $(x,x+a_2\sqrt x\log x]$ contains no prime along an
unbounded sequence of real $x$. The central region $|T\log(p/X)|\le1$
is $[x,x\e^{2/T}]$, whose upper endpoint is
$x+a_1\sqrt x\log x+O(L^2)$. Only the left endpoint could be prime.
In \eqref{explicit} with $g=f$, the pole is $a_1LF(0)+O(L/T)$ and
the other integral is $O(LM^{-6})$. The full support contains $O(L)$
possible square bases. For each higher exponent the base interval
has length $O(M^{-1/3}L)$, and there are $O(L)$ exponents.
Together with the left endpoint these terms cost $O(L^2/M)$.

On the two exterior regions retain only $w_+=\max(w,0)$ for an
upper bound on the prime sum. A fixed subinterval of length $\ell$
in the $v=T\log(p/X)$ variable has physical length
$(1+o(1))a_1ML\ell$. Consecutive intervals $(y,y+\sqrt y]$ cover
it in at most $(1+o(1))a_1L\ell+O(1)$ steps, allowing the last
interval to overhang. By \eqref{wing} each contributes at most
$36/11+\epsilon+o(1)$ in weight $\log p/\sqrt p$.
Divide by $L$, take the sequence limit, refine the partition and
let $\epsilon\downarrow0$. By \eqref{zeros},
\begin{equation}\label{obstruction}
 a_1\left(F(0)-\frac{36}{11}\int_{|v|>1}w_+(v)\dd v\right)
 \le .9589\norm F_1 .
\end{equation}

\subsection{One fixed polygon}\tagref{5}
Use the 325 integer ordinates $a_0,\ldots,a_{324}$ of Blanquer Robles
\cite{BR}, now local notation for data in \modu{Nodes}. Append $a_{325}=0$.
Interpolate $a_j/U_0$ linearly at $j/m$, where $m=65$ and $U_0=10^{12}$,
extend evenly and set the result $w_*$ to zero outside $[-5,5]$.
Writing $P_*(t)=a_0+2\sum_{j=1}^{324}a_j\cos(2\pi jt)$, we have
\[
 F_*(u)=\frac1{mU_0}\operatorname{sinc}^2(u/m)P_*(u/m),\qquad
 \norm{F_*}_1=U_0^{-1}\int_0^1 |P_*(t)|\dd t.
\]
Here $\operatorname{sinc} t=\sin(\pi t)/(\pi t)$ for $t\ne0$ and
$\operatorname{sinc}0=1$. The norm identity follows by periodizing the squared sinc, whose
integer translates sum to one. To use \eqref{obstruction}, first
smooth $w_*$ with an even nonnegative compactly supported smooth
approximate identity. This preserves $F_*(0)$, cannot increase the
norm of the inverse transform, and changes the positive exterior
integral by at most the $L^1$ approximation error. Passing to the
limit gives \eqref{obstruction} for this polygon.

For completeness, twice the positive area of a unit segment with
endpoint heights $a,b$ is zero if both are nonpositive, $a+b$
if both are nonnegative, and $\max(a,b)^2/|a-b|$ otherwise.
Sum this quantity from segment 65 through 324 and divide by $mU_0$
to include both wings. Rational comparison in \modu{Witness} gives
\[
 D_+=F_*(0)-\frac{36}{11}\int_{|v|>1}(w_*)_+(v)\dd v
 > .89874294217037060 .
\]
For the norm we use a separate integral certificate. By reflection,
split the half period into 128 cells
$t=(2i+1+y/4096)/512$, $|y|\le4096$. On each cell use a degree
eleven Taylor polynomial for the trigonometric sum. The phase table
has error at most $10^{-15}$, checked by a degree 47 expansion.
The absolute coefficient mass is at most $10^{14}$ and the twelfth
absolute moment at most $5\cdot10^{35}$. With the phase and rounding
errors the uniform error in $P_*$ is at most $20000$.

For an integer polynomial $p(y)=\sum b_s y^s$ representing the
approximation after clearing denominators, an interval with centre
$z$ and radius $d$ has variation from its centre bounded by
$V=d\sum_{s=1}^{11}|b_s|s4096^{s-1}$. If $V\le |p(z)|$, integrate
by the absolute difference of the primitive at the endpoints.
Otherwise bisect or use $2d(|p(z)|+V)$, stopping after at most
twelve subdivisions in depth. The resulting integer comparisons
in \modu{SignCell} and \modu{CellData}, with the scale restored,
give
\[
 \norm{F_*}_1\le .749596962 + 20000/10^{12}=.749596982 .
\]
In particular the calculation does not rely on the accuracy of
sampled values of the absolute integral.

\begin{proof}[Proof of Theorem~\ref{thm}]
For every fixed $a_2$ admitting the assumed unbounded sequence,
\eqref{obstruction} holds for every $0<a_1<a_2$. Therefore
\[
 a_2\le .9589\,\frac{\norm{F_*}_1}{D_+}
 <.9589\cdot .834050619151=.7997711387038939 .
\]
Taking $a_2=.7998$ proves the assertion for real $x$. Taking $x=p_n$
and any $a_2$ above the displayed bound proves eventual boundedness
and the claimed upper limit.
\end{proof}
\section{Guide to the formal proof}
The links in this section refer to the fixed revision in \cite{Lean}.
Read the Mathlib-only \src{Checks/Statement}{statements} alongside
\src{Integration/Verified}{Integration/Verified}. The two formal statements are named
\texttt{consecutivePrimeGaps} and \texttt{primeInShortInterval}. They have
no mathematical premises. The former explicitly includes boundedness.

\begin{enumerate}
\item \hypertarget{formal.1}{Short intervals.}
\modu{SharpError} specifies the uniform error.
\modu{UnitReduction} isolates the floor sum, \modu{Truncated}
supplies the convolution, and \modu{FrameTotal} combines estimates
for individual boxes. See \modu{FirstCut}, \modu{ShellCompletion}
and \modu{UnitProved} for the ordered factors and final sum.
\item \hypertarget{formal.2}{Quadratic cost.}
\modu{FiveColumns} gives the sufficient directions of all fifteen
inequalities. \modu{CrossProof} supplies the hypotheses and
\modu{PrefixSpan} connects the grid to the prefix estimates.
\item \hypertarget{formal.3}{Exterior regions.}
\modu{RosserPair}, \modu{OuterProved} and \modu{WingProof}
give the sieve remainder, prime count and passage to the two wings.
\item \hypertarget{formal.4}{Zeros.}
\src{Integration/WeilUnderRH}{WeilUnderRH} handles the explicit
formula. See \modu{InsertionProof}, \modu{MajorantProof} and
\modu{Reduction} for the two squares and their combination.
\item \hypertarget{formal.5}{Fourier witness.}
\modu{Fold}, \modu{TaylorCell} and \modu{FourierProof} verify the
integral. \modu{Conclusion} records the numerical implication.
\end{enumerate}

\par\noindent\begin{minipage}{\linewidth}
Use Git, Python 3.10 or later and Lean 4.34.1 via elan. At the cited
revision change to \texttt{papers/prime-gaps-07998} and run
\begin{verbatim}
lake exe cache get
python3 -B scripts/check_external.py --fetch --prepare-only
sh scripts/check.sh all
sh scripts/check_exports.sh apply
\end{verbatim}
\end{minipage}\par\noindent
The ordinary library build alone omits the external integrations.
The scripts fix dependency revisions and check a compatibility copy
of Zeta23 with eight syntax or lemma-name edits in four files.
The final theorems use only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound} in the transitive axiom report.
The checks concern the formal statements. The correspondence with
the mathematical question can be inspected separately in the short
statement file.

\section*{Use of artificial intelligence}
OpenAI Codex was used extensively to develop and check the mathematical
argument, construct the Lean formalization and prepare the manuscript.

\end{document}